\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,microtype,hyperref}
\hypersetup{hidelinks,pdftitle={Tracy-Widom corrections for individual eigenvalues of finite-time Laplace Gram matrices},pdfauthor={Sultan Zhanakhmetov}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}
\theoremstyle{remark}\newtheorem{remark}{Remark}
\newcommand{\LL}{\mathsf L}
\newcommand{\TW}{F_{\mathrm{TW},2}}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\E}{\mathbb E}
\newcommand{\CC}{\mathcal C}
\newcommand{\supp}{\operatorname{supp}}
\allowdisplaybreaks
\title{Tracy--Widom corrections for individual eigenvalues\\of finite-time Laplace Gram matrices}
\author{Sultan Zhanakhmetov\\[-1pt]\small\href{https://orcid.org/0009-0001-4191-7689}{ORCID 0009-0001-4191-7689}}
\date{30 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We determine the first relative change of a single eigenvalue of a deterministic Laplace Gram matrix in its critical observation window. A ratio of two Tracy--Widom distribution values gives an error of order $k^{-2/3}$ as the eigenvalue index $k$ grows, uniformly over distinct rates in a compact positive interval and arbitrary positive amplitudes. The proof extracts a characteristic root from a known approximation for sums of principal minors. On regular analytic grids we improve the relative error of the infinite-time Cauchy asymptotic to $O(n^{-1})$ and obtain the critical correction relative to its leading exponential.
\end{abstract}

\section{The change of one eigenvalue}
When observation stops at time $T$, how much of a given spectral mode is lost? A Tracy--Widom approximation for sums of principal minors is available in \cite[Section 10]{L}. Recovering one eigenvalue requires separating the motion of a single characteristic root from the change in the surrounding coefficients.

For distinct $x_0,\ldots,x_{n-1}\in[a,b]$, $0<a<b$, and $d_i>0$, put
\[
 C_{ij}=\frac{d_i d_j}{x_i+x_j},\qquad
 \LL_{ij}(T)=d_i d_j\int_0^T e^{-(x_i+x_j)t}\dd t,\qquad
 Y=\operatorname{diag}(1/x_i).
\]
Both Gram matrices are positive definite for $T>0$ by linear independence. Order eigenvalues decreasingly from one. Let $v_i$ be orthonormal eigenvectors of $C$ in this order and $\Pi_j(C)$ the leading rank-$j$ projector. The gap proved below makes the projectors unique. Define
\begin{equation}\label{centers}
 t_j=2\tr(\Pi_j(C)Y),\quad h_j^3=2\tr(\Pi_j(C)Y^3),\quad
 s_j=(T-t_j)/h_j\quad (j\ge1).
\end{equation}
Use the GUE distribution $\TW(s)=\det(I-K_{\rm Ai})_{L^2(s,\infty)}$ of Tracy and Widom \cite{TW}, where $K_{\rm Ai}(x,y)=\int_0^\infty\operatorname{Ai}(x+r)\operatorname{Ai}(y+r)\dd r$.

\begin{theorem}\label{main}
Fix $0<a<b$ and $S_0<\infty$. As $k\to\infty$, $k\le n$, set $T=t_k+h_ks$ with $|s|\le S_0$. Uniformly over all distinct nodes in $[a,b]$ and all positive amplitudes,
\begin{equation}\label{ratio}
 \frac{\lambda_k(\LL(T))}{\lambda_k(C)}
 =\frac{\TW(s_k)}{\TW(s_{k-1})}\bigl(1+O_{a,b,S_0}(k^{-2/3})\bigr).
\end{equation}
Both arguments in \eqref{ratio} use the same observation time and their own scales in \eqref{centers}. The result includes $k=n$.
\end{theorem}

\begin{corollary}
Under the same assumptions,
\begin{equation}\label{first}
 \log\frac{\lambda_k(\LL(T))}{\lambda_k(C)}
 =-\frac{2v_k^*Yv_k}{h_k}(\log\TW)'(s)+O_{a,b,S_0}(k^{-2/3}).
\end{equation}
\end{corollary}
Indeed $t_k-t_{k-1}=2v_k^*Yv_k\in[2/b,2/a]$, $h_k\asymp k^{1/3}$ and $h_k^3-h_{k-1}^3=O(1)$. Thus
\[
 s_k=s,\qquad s_{k-1}=s+2v_k^*Yv_k/h_k+O_{a,b,S_0}(k^{-1}).
\]
Since $\TW$ is positive and smooth on compact intervals \cite{TW}, Taylor expansion proves the equivalence of \eqref{first} and \eqref{ratio}. We will prove \eqref{first} directly.

\paragraph{Strategy of the proof.}
The first correction to each minor sum contains a mean over subsets of nodes. Differentiating a diagonal deformation of $C$ produces all these means at once. At the root corresponding to the $k$th eigenvalue this derivative reduces to one quadratic form in $v_k$. A uniform spectral gap controls the other coefficients. For quadrature grids a second root calculation gives the accuracy needed to replace the denominator in \eqref{ratio} by an explicit exponential.

\paragraph{Organization.}
Section~\ref{transfer} proves Theorem~\ref{main}. Section~\ref{regular} introduces the regular grids and states Proposition~\ref{cauchy} and Theorem~\ref{continuum}. Sections~\ref{sources}--\ref{theta} adapt the method of \cite{C}. The key steps are the estimate for a growing source in Lemma~\ref{grow} and the use of a theta function to isolate a single root. Section~\ref{sec:centering} proves Theorem~\ref{continuum} and Corollary~\ref{eqcenters}. Section~\ref{sec:numerics} gives numerical checks.

\paragraph{Related work.}
For background on resolution and on the continuous finite Laplace transform see \cite{BBP1,BG85}. Sampling and truncation in exponential fitting were studied in \cite{BBP2,BBP3}. For continuous rates and equidistant observations, \cite[(3.11)]{BBP3} bounds the absolute change of squared singular values. For the quadrature grids of Section~\ref{regular} with $T=n\tau$, the analogous relative Weyl bound becomes exponentially small only above $\tau_{\rm norm}(q)=S_C(q)/(2a)>\tau_c(q)$ when $k/n\to q\in(0,1)$, as shown in \cite[Remark 1]{P}. This comparison motivates the question. The proofs below are independent of \cite{P}.

The logarithmic derivative in \eqref{first} also occurs in the critical asymptotics of a Toeplitz determinant ratio in Baik, Deift and Johansson \cite[(1.6), (1.24), (2.17)--(2.18), (6.41)]{BDJ}. Bothner \cite[Corollaries 1.7 and 1.10]{Bothner} recovered fixed-index eigenvalue asymptotics for the Airy and Bessel operators from deformed Fredholm determinants. Here the index of the finite matrix grows. The coefficient in \eqref{first} depends on its individual eigenvector. Section~\ref{transfer} explains why simply dividing consecutive minor sums can change this coefficient.

\section{From a mixture of minors to one root}\label{transfer}
We first state precisely the information about principal minors that we use. The spectral gap will allow us to sum the errors in this information uniformly even when the nodes approach each other.

\subsection{A gap and a centered estimate}
Put $X=Y^{-1}$, $c=\sqrt{ab}$ and $J=(X-cI)(X+cI)^{-1}$. For the column $d=(d_i)$ we have $XC+CX=dd^*$ and hence
\[
 C-JCJ=2c(X+cI)^{-1}dd^*(X+cI)^{-1}.
\]
Rank-one interlacing and the singular value bound for multiplication by $J$ give
\begin{equation}\label{gap}
 \lambda_{i+1}(C)\le\lambda_i(JCJ)\le\rho\lambda_i(C),\qquad
 \rho=\left(\frac{\sqrt b-\sqrt a}{\sqrt b+\sqrt a}\right)^2<1.
\end{equation}
In the second inequality use $JCJ=(JC^{1/2})(JC^{1/2})^*$ and $\|J\|^2\le\rho$. The same bound holds for every positive diagonal rescaling of $C$.

For a positive definite matrix $K$, write $Z_m(K)=\sum_{|I|=m}\det K_I$ for the sum over principal submatrices, $Z_0=1$. Define
\[
 R_m(T)=Z_m(\LL(T))/Z_m(C),\qquad
 \mathbb P_m(I)=\det C_I/Z_m(C),\quad |I|=m.
\]
Then $0\le R_m\le1$ by $\LL(T)\preceq C$. Write $t_I=2\sum_{i\in I}x_i^{-1}$, $h_I^3=2\sum_{i\in I}x_i^{-3}$ and $\bar t_m=\E_m t_I$. For $m=0$ set $\bar t_0=t_0=0$.

The conditional distribution in \cite[Section 10]{L} is an exponential last-passage probability with equal row and column parameter lists. We need only the following two consequences of that analysis, in the notation of \cite[(13), Corollary 2, (14)]{L}:
\begin{align}
 \E_m |t_I-t_m|^2+\E_m|h_I^3-h_m^3|^2&=O_{a,b}(1),\label{mom}\\
 R_m(\bar t_m+h_m u)&=\TW(u)+O_{a,b,B}(m^{-2/3})\quad (|u|\le B).\label{mean}
\end{align}
The second estimate holds as $m\to\infty$, $m\le n$. These inputs allow arbitrary positive amplitudes and require only distinct rates in $[a,b]$. The first gives $|\bar t_m-t_m|=O(1)$, as required to use the mean-centered case of (14) there. The weaker error of order $m^{-1/3}$ at the projector center would be as large as the term sought.

\begin{lemma}\label{local}
Put $h=h_k$ and $T=t_k+hs$ as in Theorem~\ref{main}. For every $0\le m\le n$,
\[
 R_m(T)=\TW(s)-\frac{\TW'(s)}h(\bar t_m-t_k)
 +O_{a,b,S_0}\left(\frac{(1+|m-k|)^2}{h^2}\right).
\]
\end{lemma}
\begin{proof}
For $|m-k|\le h$ we have $m\asymp k$, $|\bar t_m-t_k|\le C(1+|m-k|)$ and $h_m/h=1+O(|m-k|/k)$. Thus $(T-\bar t_m)/h_m$ stays in one enlarged compact interval. Replacing $h_m$ by $h$ in this argument costs $O(|m-k|/k)$. Apply \eqref{mean} and expand about $s$. For $|m-k|>h$ the proposed error dominates both a constant and $(1+|m-k|)/h$, which suffices by $0\le R_m\le1$.
\end{proof}

\subsection{The coefficient at the moving root}
Scale both determinants by the same eigenvalue $\lambda=\lambda_k(C)$ and the same denominator $D(w)=w^k\prod_{i\le k}(\lambda_i(C)/\lambda)$. Write
\[
 P(w)=\frac{\det(I+wC/\lambda)}{D(w)}=\sum_{m=0}^n p_m w^{m-k},
 \qquad Q(w)=\frac{\det(I+w\LL(T)/\lambda)}{D(w)}.
\]
The coefficient in $Q$ is $p_mR_m(T)$. On every fixed annulus $0<r\le|w|\le R$,
\[
 P(w)=(1+w^{-1})\prod_{i<k}\left(1+\frac{\lambda}{w\lambda_i(C)}\right)
 \prod_{i>k}\left(1+\frac{w\lambda_i(C)}\lambda\right).
\]
By \eqref{gap} the products at $r/2$ and $2R$ are bounded independently of the sizes. Since $p_m\ge0$, these bounds absorb the factor $(1+|m-k|)^2$ in the absolute sum at $|w|$. Lemma~\ref{local} therefore gives
\begin{equation}\label{poly}
 Q(w)=\TW(s)P(w)-\frac{\TW'(s)}h B(w)+O(h^{-2}),\quad
 B(w)=\sum_{m=0}^n p_m(\bar t_m-t_k)w^{m-k}.
\end{equation}
Both $P$ and $B$ are uniformly bounded on fixed annuli, as are their derivatives on smaller annuli.

Consider $C(u)=e^{uY}Ce^{uY}$ for real $u$. Form $P_u$ by changing only the numerator of $P$ to $\det(I+wC(u)/\lambda)$. Each minor is multiplied by $e^{ut_I}$, so
\[
 \left.\partial_uP_u(w)\right|_{u=0}=B(w)+t_kP(w).
\]
The simple zero $w(u)=-\lambda/\lambda_k(C(u))$ satisfies $w(0)=-1$. Differentiating the eigenvalue equation and using $C'(0)=YC+CY$ gives $w'(0)=2v_k^*Yv_k$. Thus differentiating $P_u(w(u))=0$ yields
\begin{equation}\label{key}
 B(-1)=-2v_k^*Yv_k\,P'(-1).
\end{equation}

\begin{proof}[Completion of the proof of Theorem~\ref{main}]
Choose $\rho<r<1<R<1/\rho$. On this closed annulus,
\[
 \left|\frac{P(w)}{1+w^{-1}}\right|
 \ge \prod_{i\ge1}(1-\rho^i/r)(1-R\rho^i)>0
\]
with the removable value at $-1$. Since $\TW(s)$ has a positive minimum on the prescribed compact, Rouch\'e's theorem applied to $w^kQ$ and $w^k\TW(s)P$ on the two circles gives $k-1$ and $k$ zeros respectively. The root between them is $w_*=-\lambda/\lambda_k(\LL(T))$, including when the second product of $P$ is empty. Equation \eqref{poly} and the lower bound imply $w_*+1=O(h^{-1})$. Expand at $-1$ and use \eqref{key} and $|P'(-1)|\ge\prod_{i\ge1}(1-\rho^i)^2$. We obtain
\[
 w_*+1=-\frac{2v_k^*Yv_k}{h}\frac{\TW'(s)}{\TW(s)}+O(h^{-2}).
\]
Taking $-\log|w_*|$ gives \eqref{first} and hence \eqref{ratio}.
\end{proof}

\begin{remark}[Why two minor sums do not suffice]
Dividing the two estimates of Lemma~\ref{local} gives the coefficient $\bar t_k-\bar t_{k-1}$ in place of $t_k-t_{k-1}$. The construction in the remark following \cite[Corollary 2]{L} shows why this matters. Take $n=k$, $k-2$ distinct rates $y$ in $[5/4,7/4]$ with common amplitude $M$, and two rates $x=1,2$ with amplitudes $2\prod_y |(x+y)/(x-y)|$. As $M\to\infty$ at fixed $k$, the Schur complement of the large block is, up to diagonal signs,
$\left(\begin{smallmatrix}2&4/3\\4/3&1\end{smallmatrix}\right)$
by the Cauchy determinant formula. Block inversion gives the limit of $C^{-1}$ as zero on the large block and the inverse Schur complement on the last two coordinates. Thus the leading $k-1$ projector assigns diagonal weight $(1+3/\sqrt{73})/2$ to rate 1. By the two diagonal minors of the complement, its inclusion probability tends to $2/3$. Since $t_k=\bar t_k$, the two increments differ in absolute value by a quantity tending to $|(1+3/\sqrt{73})/2-2/3|>0$ if $M=M(k)$ is chosen with errors below $1/k$. This affects the term of order $k^{-1/3}$.
\end{remark}

\section{A formula in equilibrium quantities}\label{regular}
Theorem~\ref{main} uses the exact spectrum of $C$. We now specify a class of grids on which the leading exponential can replace $\lambda_k(C)$ without hiding the critical correction.

Let $\varphi$ be real analytic near $[0,1]$ with $\varphi(0)=a>0$, $\varphi(1)=b$ and $\varphi'>0$ throughout. Set
\[
 t_i^{\rm grid}=(i+1/2)/n,\quad x_i=\varphi(t_i^{\rm grid}),\quad
 w_i=\varphi'(t_i^{\rm grid})/n,\quad d_i=\sqrt{w_i},\quad
 \gamma_0=\varphi_\#\dd t .
\]
For $0<v<1$, let $\mu_v$ minimize $E(\sigma)=\int G\sigma\dd\sigma$ among measures $0\le\sigma\le\gamma_0$ of mass $v$, where $G(x,y)=\log((x+y)/|x-y|)$ and $G\sigma(x)=\int G(x,y)\dd\sigma(y)$. Define
\[
 F_C(v)=E(\mu_v),\quad S_C=F_C',\quad
 \tau_c(v)=2\mu_v(x^{-1}),\quad m_3(v)=\mu_v(x^{-3}),
 \qquad \sigma(f)=\int f\dd\sigma .
\]
Here $\mu_v$ has mass $v$. Our $S_C$ is $S_\varphi$ of \cite{C}, whose interaction kernel is $2G$ and whose energy functional for holes includes a factor $1/2$.

\paragraph{Regularity at $q$.}
Fix $0<q<1$. For $v$ in a neighborhood of $q$, suppose the holes $\gamma_0-\mu_v$ are supported on a single closed interval $I_v=[l_v,r_v]\Subset(a,b)$ with endpoints continuous in $v$. Their Lebesgue density there is a positive smooth factor times $\sqrt{(x-l_v)(r_v-x)}$, with the factor positive through both endpoints. The density relative to $\gamma_0$ is strictly below one throughout. These are the positive-grid assumptions (G), (F) of \cite{C} in physical coordinates. The grid inequalities in (G) follow from the upper and lower derivative bounds and $a>0$. For the uniform grid on $[1,2]$ see \cite[Theorem 1.3]{C}.

Write $\widehat\omega_q$ for the physical pushforward in \cite[(1.1)]{C}, the probability on $I_q=[l_q,r_q]$ with density proportional to $[(x^2-l_q^2)(r_q^2-x^2)]^{-1/2}$. We use
\begin{equation}\label{mass}
 \tau_c'(q)=2\widehat\omega_q(x^{-1}).
\end{equation}
Indeed the occupied density is strictly between its bounds inside $I_q$, both exterior intervals are saturated and the potential has a strict exterior gap by \cite[Lemma 2.1]{C}. Thus the mass derivative argument of \cite[Section 9]{L} applies. Monotonicity of $\mu_v$ in $v$ from \cite[Section 5]{L} also gives $|m_3(v)-m_3(q)|\le a^{-3}|v-q|$.

\begin{proposition}\label{cauchy}
On a grid regular at $q$, for every fixed $K,u_0<\infty$, uniformly for $|k-nq|\le K$ and real $|u|\le u_0$,
\begin{equation}\label{rate}
 \log\lambda_k(e^{uY}Ce^{uY})=\log(2\pi)-nS_C((k-1/2)/n)
 +2u\widehat\omega_q(x^{-1})+O(n^{-1}).
\end{equation}
\end{proposition}
This sharpens the $o(1)$ error of \cite[Theorem 1.1]{C} for the analytic tilts needed here. It makes no assertion about the rate for arbitrary smooth weights. Sections~\ref{sources} and \ref{theta} prove the proposition.

\begin{theorem}\label{continuum}
On a grid regular at $q$ with the quadrature amplitudes above, let $|k-nq|\le K$, $H_n=(2nm_3(q))^{1/3}$ and $T=n\tau_c(q)+H_ns$. Uniformly for $|s|\le S_0$ and fixed $K,S_0$,
\begin{equation}\label{bulk}
 \frac{\lambda_k(\LL(T))}{2\pi\exp[-nS_C((k-1/2)/n)]}
 =1-\frac{\tau_c'(q)}{H_n}(\log\TW)'(s)+O(n^{-2/3}).
\end{equation}
\end{theorem}
The leading correction is the negative logarithmic derivative of $\TW$ at $s$ multiplied by $\tau_c'(q)/H_n$, the leading spacing between consecutive critical times in units of $H_n$.
The window has width of order $n^{1/3}$ in $T$ and $n^{-2/3}$ in $T/n$. Its leading relative change is of order $n^{-1/3}$. The constants may depend on the grid and on $q$.

\section{A uniform estimate for growing sources}\label{sources}
A finite collection of nearby coefficients does not give a rate for a characteristic root. We prepare the coefficients for all shifts up to $\lceil\log n\rceil$ while keeping a single equilibrium problem fixed.

\subsection{Complementary minors}
Write $d=1-q$, $m=k+j$, $\ell=n-m$, $b_\ell=\ell-nd$, $N_n=\lceil\log n\rceil$. Throughout this section $|j|\le N_n+2$. On a sufficiently small fixed compact interval $X_0$ containing $I_q$ in its interior and contained in $(a,b)$ put
\[
 V=2G\gamma_0,\quad W=V/d,\quad \theta=(\gamma_0-\mu_q)/d,\qquad g(x)=-2u/x .
\]
The field $V$ is analytic there by \cite[Lemma 2.2]{C}. For a source $H$ put
\[
 I_\ell[W;H]=\frac1{\ell!}\int_{X_0^\ell}
 \prod_{i=1}^\ell e^{\ell W(y_i)+H(y_i)}\frac{\dd y_i}{2y_i}
 \prod_{i<j}\left(\frac{y_i-y_j}{y_i+y_j}\right)^2 .
\]
By \cite[Lemma 5.1]{C}, $W-2G\theta$ is constant on $I_q$ and strictly smaller off $I_q$ in $X_0$. The square-root density factor for $\theta$ is analytic and positive across $X_0$ after shrinking it. These are condition (P) with a single field and the additional strictness of \cite[Theorem 10.1]{C}.

\begin{lemma}\label{disc}
There is a fixed analytic function $J_1$ near $X_0$ such that, uniformly for the indicated shifts and tilts,
\begin{align}
 \log Z_m(C(u))&=\log\det C(u)-\ell\log(4\pi^2)
 +\log I_\ell[W;H_\ell]+O(n^{-2}),\label{D}\\
 H_\ell&=-b_\ell W+g+J_1/n.\notag
\end{align}
\end{lemma}
\begin{proof}
The complementary minor identity of \cite[Lemma 3.1]{C} gives, after taking out $\det C(u)(4\pi^2)^{-\ell}$, the sum over $\ell$ missing nodes with the same pair factors as the integral and single-node weights
\[
 \frac{v_i e^{g(x_i)}}{2x_i},\qquad
 v_i=\frac{4\pi^2}{w_i}\left(2x_i\prod_{p\ne i}
 \frac{x_i+x_p}{|x_i-x_p|}\right)^2 .
\]
On interior compact sets (3.1) there gives
\[
 v_i=w_i\exp(nV(x_i)+J_1(x_i)/n+O(n^{-3})),
\]
with $J_1=r\circ\varphi^{-1}$ for the analytic interior correction of that formula. The logarithmic error summed over a configuration is $O(n^{-2})$. We keep $J_1/n$ in the integrand until after quadrature.

We detail why the localization and quadrature argument of \cite[Lemmas 4.1--4.3]{C} allows these shifts.

\noindent\textit{Concentration.} Write $\Omega=\varphi^{-1}(X_0)$ and $\eta=(\varphi^{-1})_\#(d\theta)$. The mass of each empirical measure $n^{-1}\sum\delta_{t_i}$ tends to $d$. The full discrete sum and every mixed integral on $\Omega$ with some midpoint and some continuous coordinates concentrate about $\eta$ with probability loss $e^{-cn^2}$ outside any fixed weak neighborhood. Indeed, truncating the positive interaction $2G$ at height $M$ gives an upper bound with diagonal cost $\ell M$ in the log weight. Passing to weak limits and then increasing $M$ gives the functional $\xi(V)-E(\xi)$ in physical coordinates. Its maximizer is unique in both classes by \cite[Lemma 2.1]{C}, with the grid cap in the full sum and without it on $X_0$. The rough error in the full log weights is $O(n\log n)$ by \cite[Lemma 3.1]{C}.

\noindent\textit{Lower bound.} For a matching lower bound, the $\ell$ midpoint quantiles of $\eta/d$ are separated by at least $d/(\ell\|\eta\|_\infty)>(1+c)/n$, using the density norm. Rounding the grid coordinates and integrating the others within a sufficiently small multiple of $1/n$ preserves gaps of order $1/n$. Pairs within $\epsilon n$ ranks contribute at most $C n^{-1}\sum_{p\le\epsilon n}\log(Cn/p)$ to the normalized singular energy. Volume and factorial costs are $O(n\log n)$. Compactness gives uniformity over coordinate types and shifts.

\noindent\textit{Localization.} On good remaining configurations the strict exterior gap lowers the exponent of an exterior node by $cn$. A fixed interval inside the band contains a positive fraction of vacant grid nodes by the strict density bound. At any such node the short-distance contribution has the preceding logarithmic sum bound by grid spacing. For a continuous coordinate Jensen's inequality over this interval works because the averaged logarithmic kernel is continuous. This proves exponential localization and permits an $O(1/n)$ alignment of the two integration endpoints in grid coordinates.

\noindent\textit{Replacement.} For each replacement the analytic prefactor contains $e^{g+J_1/n}$, uniformly bounded on a common rectangle and bounded below on the real interval. The leading exponent is still $nV$, since $\ell W-b_\ell W=nV$. At height $y$ the growth of its limiting effective potential in grid coordinates is at most $2\pi\|\eta\|_\infty |y|+O(y^2)$ by integrating $\log(1+y^2/t^2)$ over the line. The analytic terms are real on the axis. Choose a small fixed height, leaving a positive margin below $2\pi|y|$, and use the strict gap on vertical sides. These bounds persist in a fixed weak neighborhood by continuity on the horizontal edges and upper semicontinuity on the sides. The relative midpoint estimate \cite[Lemma 4.2]{C} now gives error $O(e^{-c'n})$ against the continuous conditional integral. The bad remaining configurations have relative mass $O(e^{-c''n^2})$ under each adjacent mixed law separately. Multiplying the $\ell$ successive ratios and restoring the endpoints proves \eqref{D}.
\end{proof}

\subsection{The three moment estimates}
The source in \eqref{D} can grow logarithmically. We extend the bounded-source estimate of \cite[Lemma 8.1]{C} by tracking the source in the first loop equation.

\begin{lemma}\label{grow}
If $1\le A\le C_0\log\ell$ and $H$ is real on $X_0$ with holomorphic norm at most $C_0 A$ on a fixed complex neighborhood, then
\begin{equation}\label{int}
 \log\frac{I_\ell[W;H]}{I_\ell[W;0]}
 =\ell\theta(H)+\tfrac12\CC(H,H)+O(A^3/\ell).
\end{equation}
Here $\CC$ is the symmetric form in \cite[Lemma 8.1]{C} for $W$.
\end{lemma}
\begin{proof}
Use the probability density of $I_\ell[W;vH]$, $0\le v\le1$, and write $P_\ell=\ell^{-1}\sum\delta_{y_i}$, $\Delta=P_\ell-\theta$, $X_f=\Delta(f)$. Set $\alpha=A/\ell$ and $z=(\log\ell/\ell)^{1/2}$. We need uniform estimates only through the fifth moment.

The density relative to the zero-source law is at most $e^{2\ell\|H\|_\infty}$. Hence the truncated energy bound in the proof of \cite[Lemma 5.2]{C} retains the form
\[
 \Pr\{E_\ell(\Delta)>t^2\}\le
 \min(1,\exp(-\ell^2t^2/2+C\ell\log\ell)).
\]
Here $E_\ell$ uses the first $\ell$ terms of the kernel $2G=4\sum_{j\ge0}e^{-(2j+1)|\log x-\log y|}/(2j+1)$. The first term bounds the squared negative Sobolev norm of order one in log coordinates, so $|X_f|\le C\|f\|_{C^1}\sqrt{E_\ell(\Delta)}$ by extension and Fourier duality. Splitting the tail integral at a sufficiently large multiple of $z$ gives $\E_v|X_f|^i=O_i(z^i)$ for bounded $C^1$ tests.

For boundary terms compare the conditional density of just one coordinate with its zero-source version, at cost $e^{2\|H\|_\infty}$. The proof of \cite[Lemma 5.3]{C} bounds the latter at either endpoint by $e^{-c\ell}$ for remaining configurations close to $\theta$ and by $e^{C\ell}$ in general. The first bound uses the strict gap and a Jensen lower bound obtained by averaging against $\theta$. The second uses boundedness of its potential. The exceptional probability is $O(e^{-c'\ell^2})$ by the preceding estimate, smooth approximation of the fixed weak tests and deletion of one point. Thus boundary errors remain exponentially small.

For analytic $f$ the inverse in \cite[Lemma 6.1]{C} gives $\kappa=\mathcal R f$ with
\[
 \kappa W'+2Q_\kappa(\,\cdot\,,\theta)=f-\widehat\omega_q(f),\quad
 Q_\kappa(x,y)=\frac{\kappa(x)-\kappa(y)}{x-y}-\frac{\kappa(x)+\kappa(y)}{x+y},
 \quad \CC(f,g)=-\theta(\kappa g').
\]
The inverse is bounded on every smaller tubular neighborhood, and $Q_\kappa$ extends across the diagonal. For tests $f_1,\ldots,f_j$ put $\kappa=\mathcal R f_1$, $P=\prod_{i=2}^j X_{f_i}$ and let $P_i$ omit factor $i$. Integration by parts as in \cite[(6.1)]{C} gives
\begin{align*}
 \E_v[X_{f_1}P]={}&-\E_v[P Q_\kappa(\Delta,\Delta)]
 -\frac v\ell\E_v[P P_\ell(\kappa H')]\\
 &-\ell^{-2}\sum_{i=2}^j\E_v[P_iP_\ell(\kappa f_i')]+O(e^{-c\ell}).
\end{align*}
Indeed pairing the interaction derivatives produces the off-diagonal terms. The derivative of $\kappa$ and the reference measure $\dd y/(2y)$ supply exactly $Q_\kappa(y,y)=\kappa'(y)-\kappa(y)/y$. The constant term cancels by stationarity under transport, and the linear term follows from the inverse identity.

Let $a_j$ bound the supremum of $|\E_v\prod_{i=1}^j X_{f_i}|$ over tests of holomorphic norm at most one on a fixed tube. Take $a_0=1$, $a_{-1}=0$. On the right below the tube is smaller by a fixed amount. The double Cauchy formula writes the quadratic term as a double integral against $X_{(z_1-\cdot)^{-1}}X_{(z_2-\cdot)^{-1}}$ on intermediate contours. Resolvents and divided differences are bounded using the spare radii. Splitting $P_\ell=\theta+\Delta$ therefore gives
\[
 a_j\le C_j\{a_{j+1}+\alpha(a_j+a_{j-1})
       +\ell^{-2}(a_{j-1}+a_{j-2})+e^{-c\ell}\}.
\]
Start with $a_i=O(z^i)$ for $1\le i\le5$ by H\"older. Each step below uses a fresh larger tube, all inside the domain of analyticity. Since $\alpha=O(z^2)$, first obtain $a_2=O(z^3)$ and $a_4=O(z^5)$. Next,
\[
 a_1=O(z^3+\alpha)=O(\alpha),\qquad
 a_3=O(z^5+\alpha z^3+\ell^{-2}z)=O(z^5).
\]
Finally $a_2=O(z^5+\alpha z^3+\alpha^2+\ell^{-2})=O(\alpha^2)$ because $z^3=o(\ell^{-1})$ and $z^5=o(\ell^{-2})$.

With $j=1$ and $f_1=H/A$ the quadratic term is $O(\alpha^2)$ and the error in replacing $P_\ell$ by $\theta$ in the source term is $O(\alpha a_1)$. Multiplying by $A$ gives
\[
 \E_v X_H=v\CC(H,H)/\ell+O(A^3/\ell^2).
\]
Integrating $\ell\E_v P_\ell(H)$ from $v=0$ to $1$ proves \eqref{int}.
\end{proof}

\section{The Cauchy eigenvalue to relative order 1/n}\label{theta}
We compare nearby coefficients at fixed field and then locate one zero of the generating polynomial. The moving range of shifts is needed only for the rate in the second step.

\subsection{One expansion for all nearby sizes}
Put $f_W=\theta(W)-E(\theta)$ and $L=S_C'(q)$. The fixed-field inputs from \cite[Theorem 10.1 and Lemma 10.2]{C} are
\begin{align*}
 \log I_\ell[W;0]&=\ell^2 f_W+\ell\log(2\pi)-\tfrac1{12}\log\ell+C_W+O(\ell^{-1}),\\
 \theta(g)-\CC(g,W)&=\widehat\omega_q(g).
\end{align*}
The first formula uses the expansions of \cite{BG,BGK} through \cite[Section 10]{C}. Only one field and one integration interval occur, so $C_W$ is common to all shifts.

For clarity about the mass derivative, put
\[
 \Phi(u_*)=\sup_{\sigma\in\mathcal P(X_0)}
 \{u_*\sigma(V)-E(\sigma)\},\qquad
 \mathcal F(p)=p^2\Phi(1/p)
\]
where $\mathcal P(X_0)$ denotes probability measures. For $p$ near $d$, the holes of mass $p$ are supported in $X_0$ and maximize the unconstrained hole functional there by \cite[Lemma 2.1]{C}. Thus $\mathcal F(p)=E(\gamma_0)-F_C(1-p)$ and $\Phi(1/d)=f_W$. By \cite[Lemma 8.2]{C},
\[
 \Phi'(1/d+t)=\theta(V)+t\CC(V,V)+O(t^2),\qquad L>0 .
\]
Substituting into $\mathcal F'(p)=2p\Phi(1/p)-\Phi'(1/p)$ and integrating the expansion of $\Phi'$ for the first term gives
\begin{align}
 S_C(q+y)&=S_C(q)+Ly+O(y^2),\label{action}\\
 S_C(q)&=d(2f_W-\theta(W)),\qquad
 -L/2=f_W-\theta(W)+\tfrac12\CC(W,W).\notag
\end{align}

Use Lemma~\ref{grow} in \eqref{D} with $A=1+|b_\ell|$. The term $\ell\theta(J_1/n)$ is $d\theta(J_1)+O(A/n)$ and all covariance terms containing $J_1/n$ are $O(A/n)$. Replacing $\log\ell$ by $\log(nd)$ also costs $O(A/n)$. In the remaining expansion the coefficient of $nb_\ell$ is $S_C(q)$, the quadratic coefficient is $-L/2$ and the linear contribution from $g$ is $b_\ell\widehat\omega_q(g)$. The complementary minors supply $-\ell\log(4\pi^2)$ and the integral restores $\ell\log(2\pi)$. Therefore, with $\delta=k-nq$ and $b_\ell=-\delta-j$,
\begin{equation}\label{coef}
 \begin{split}
 \log Z_{k+j}(C(u))={}&K_n(u)+b_\ell[nS_C(q)-\log(2\pi)+\widehat\omega_q(g)]\\
 &-\tfrac12 L b_\ell^2+E_j,\qquad |E_j|\le C(1+|j|)^3/n .
 \end{split}
\end{equation}
Here $K_n(u)$ is independent of $j$. For each fixed $p\ge1$, whenever all shifted indices are in range,
\[
 |\Delta^p E_j|\le C2^p(1+|j|+p)^3/n,\qquad \Delta E_j=E_{j+1}-E_j .
\]
Oscillations such as $(-1)^j/n$ preclude gaining an extra inverse power by subtraction alone.

\subsection{The zero selected by the midpoint}
\begin{proof}[Proof of Proposition~\ref{cauchy}]
Let $\Lambda=2\pi\exp[-nS_C((k-1/2)/n)-\widehat\omega_q(g)]$, $\beta=e^{-L}$ and write $Z_m=Z_m(C(u))$. Normalize by the middle coefficient:
\[
 P_n(w)=\frac{\det(I+wC(u)/\Lambda)}{Z_k(w/\Lambda)^k}
 =\sum_{j=-k}^{n-k}c_j w^j,\qquad c_j=Z_{k+j}/(Z_k\Lambda^j).
\]
Subtract \eqref{coef} at $j$ and zero. By \eqref{action} the terms involving $\delta$ combine as
\[
 -L\delta j-Lj^2/2+L(\delta-1/2)j=-Lj(j+1)/2.
\]
This gives
\[
 \log c_j=-Lj(j+1)/2+O((1+|j|)^3/n),\qquad |j|\le N_n+1 .
\]
On $0<r\le|w|\le R$ the total error for $|j|\le N_n$ is bounded by
\[
 \frac Cn\sum_{j\in\mathbb Z}(1+|j|)^3\beta^{j(j+1)/2}\max(r^j,R^j)=O(n^{-1})
\]
since $N_n^3/n=o(1)$. The characteristic roots are negative, so Newton's inequalities give log-concavity of $c_j$. The ratios of consecutive absolute terms going outwards from $N_n$ and $-N_n$ are at most $R\beta^{N_n+1}e^{O(N_n^3/n)}$ and $r^{-1}\beta^{N_n}e^{O(N_n^3/n)}$. Both are eventually below $1/2$ and subsequent ratios cannot increase. The tails are $O(e^{-cN_n^2})=o(n^{-1})$, as are those of the limiting series. The Jacobi triple product yields
\[
 P_n(w)=\Theta(w)+O(n^{-1}),\qquad
 \Theta(w)=\sum_{j\in\mathbb Z}\beta^{j(j+1)/2}w^j
 =\prod_{i\ge1}(1-\beta^i)(1+\beta^i w)(1+\beta^{i-1}/w).
\]
Choose $\beta<r<1<R<1/\beta$. The image curves of the two circles under $\Theta$ have winding numbers $-1$ and zero about the origin, since only $1+1/w$ can contribute. Uniform approximation preserves these indices for $P_n$. Its pole of order $k$ gives $k-1$ and $k$ zeros inside the respective circles. Thus $w_*=-\Lambda/\lambda_k(C(u))$ lies between them. On the whole annulus, with the removable value at $-1$,
\[
 \left|\frac{\Theta(w)}{w+1}\right|
 \ge R^{-1}\prod_{i\ge1}(1-\beta^i)(1-R\beta^i)(1-\beta^i/r)>0 .
\]
At $w_*$ we obtain $|w_*+1|=O(n^{-1})$. Since $-\widehat\omega_q(g)=2u\widehat\omega_q(x^{-1})$, taking logarithms proves \eqref{rate}.
\end{proof}

\section{Centering at the equilibrium time}\label{sec:centering}
Two approximations are needed to pass from \eqref{first} to \eqref{bulk}. We estimate sums over the leading subspace by exponential moments and a single diagonal matrix element by a secant.

\begin{proof}[Proof of Theorem~\ref{continuum}]
First,
\begin{equation}\label{shift}
 t_k=n\tau_c(q)+O(1),\qquad h_k^3=2nm_3(q)+O(1).
\end{equation}
We include the argument from \cite[Section 10]{L} to specify the accuracy. Take $f(x)=x^{-1}$ or $x^{-3}$, and $z=\pm1$. Tilting the selected nodes by $\exp(z\sum_{i\in I} f(x_i))$ multiplies the full determinant by $\exp(z\sum_i f(x_i))$ and gives source $-zf$ on the holes. The proof of Lemma~\ref{disc} applies to either fixed analytic source. At $m=k$ the shift $b_\ell$ is bounded. By \eqref{int} the change in the log integral is $-z\ell\theta(f)+O(1)$. Midpoint quadrature gives
\[
 \log\E_k\exp\left(z\sum_{i\in I}f(x_i)\right)
 =zn\gamma_0(f)-z\ell\theta(f)+O(1)=zn\mu_q(f)+O(1).
\]
The two signs bound the second moment of the centered sum, so \eqref{mom} yields \eqref{shift}.

Now put $p_n(u)=\log\lambda_k(C(u))$. With eigenpairs evaluated at $u$, differentiating the simple eigenvalue and its unit eigenvector gives
\[
 p_n'(u)=2v_k^*Yv_k,\qquad
 p_n''(u)=4\sum_{i\ne k}
 \frac{\lambda_i+\lambda_k}{\lambda_k-\lambda_i}|v_i^*Yv_k|^2.
\]
Indeed the component of $v_k'$ along $v_i$ is $v_i^*C'(u)v_k/(\lambda_k-\lambda_i)$. By \eqref{gap}, $|p_n''|\le4(1+\rho)/(a^2(1-\rho))$. Comparing $p_n'(0)$ with the secant of step $u=n^{-1/2}$ in \eqref{rate}, using \eqref{mass}, gives
\[
 2v_k^*Yv_k=\tau_c'(q)+O(u+(nu)^{-1})=\tau_c'(q)+O(n^{-1/2}).
\]
This avoids differentiating the remainder.

At $T=n\tau_c(q)+H_ns$, equation \eqref{shift} gives $s_k=s+O(n^{-1/3})$ and $h_k^{-1}=H_n^{-1}+O(n^{-4/3})$. In \eqref{first} the change of argument costs $O(n^{-2/3})$ by boundedness of $(\log\TW)''$ on a larger compact. The secant error contributes $O(n^{-5/6})$. Add \eqref{rate} at zero tilt and exponentiate. The square of the first correction is $O(n^{-2/3})$, proving \eqref{bulk}.
\end{proof}

\begin{corollary}[Finite difference with equilibrium centers]\label{eqcenters}
For $j=k,k-1$ put
$\widehat s_j=(T-n\tau_c(j/n))/(2nm_3(j/n))^{1/3}$.
Under the assumptions of Theorem~\ref{continuum},
\[
 \log\frac{\lambda_k(\LL(T))}{2\pi\exp[-nS_C((k-1/2)/n)]}
 =\log\TW(\widehat s_k)-\log\TW(\widehat s_{k-1})+O(n^{-2/3}).
\]
\end{corollary}
\begin{proof}
To control the increment in the center, take a fixed real analytic test $f$
and $\kappa=\mathcal R f$ as in Section~\ref{sources}. Write
$\nu_v=\gamma_0-\mu_v$ and $\sigma=\mu_{q+y}-\mu_q$.
For small $|y|$, both hole measures maximize $\nu(V)-E(\nu)$
at their respective masses among measures on $X_0$ without a density cap
by \cite[Lemma 2.1]{C}. Their supports are interior, so transport by
$x\mapsto x+\epsilon \kappa(x)$ gives
$\nu_v(\kappa V')+Q_\kappa(\nu_v,\nu_v)=0$ for $v=q,q+y$.
The divided difference in $Q_\kappa$ is bounded.
Subtract these identities using $\nu_q=d\theta$, $\nu_{q+y}=d\theta-\sigma$
and $V=dW$. By \cite[Lemma 6.1]{C}, the inverse relation holds throughout $X_0$.
This is needed since $\supp\sigma\subset I_q\cup I_{q+y}$ may extend beyond $I_q$.
Integrating that relation against $\sigma$ yields
\[
 d\{\sigma(f)-y\widehat\omega_q(f)\}=Q_\kappa(\sigma,\sigma).
\]
By the ordering in \cite[Section 5]{L}, $\|\sigma\|_{\rm TV}=|y|$.
Thus $|Q_\kappa(\sigma,\sigma)|\le \|Q_\kappa\|_{\infty,X_0^2} y^2$.
Taking $f(x)=x^{-1}$ now gives
$\tau_c(q+y)=\tau_c(q)+y\tau_c'(q)+O(y^2)$.
Since $|k-nq|\le K$ and $m_3$ is Lipschitz and positive near $q$,
\[
 \widehat s_j=s-(j-nq)\tau_c'(q)/H_n+O(n^{-1}).
\]
The two arguments differ by $\widehat s_{k-1}-\widehat s_k=\tau_c'(q)/H_n+O(n^{-1})$.
Taylor expansion of $\log\TW$ and the logarithm of \eqref{bulk}
prove the assertion.
\end{proof}

\section{Numerical comparison}\label{sec:numerics}
We compare the two forms of Theorem~\ref{main} at finite sizes. For uniform midpoints on $[1,2]$ with weights $1/n$, $k=n/2$ and $T=t_k+h_ks$, let $y$ denote the logarithm on the left of \eqref{first}. Let $D_{\rm fd}$ be $\log\TW(s_k)-\log\TW(s_{k-1})$ and $D_{\rm der}$ the leading term on the right of \eqref{first}. The last column uses unrounded values.
\begin{center}
\small
\begin{tabular}{rr rrr r}
\toprule
$n$&$s$&$y$&$D_{\rm fd}$&$D_{\rm der}$&$|y-D_{\rm der}|/|y-D_{\rm fd}|$\\
\midrule
$16$&$-1$&$-0.1684986$&$-0.1585456$&$-0.2614824$&$9.34$\\
$16$&$0$&$-0.0229650$&$-0.0263986$&$-0.0510707$&$8.19$\\
$16$&$1$&$-0.0019341$&$-0.0022869$&$-0.0052048$&$9.27$\\
\addlinespace[2pt]
$32$&$-1$&$-0.1447027$&$-0.1386984$&$-0.2069604$&$10.37$\\
$32$&$0$&$-0.0217317$&$-0.0236794$&$-0.0404219$&$9.60$\\
$32$&$1$&$-0.0018830$&$-0.0021030$&$-0.0041196$&$10.16$\\
\addlinespace[2pt]
$48$&$-1$&$-0.1316626$&$-0.1272324$&$-0.1806392$&$11.06$\\
$48$&$0$&$-0.0206357$&$-0.0220098$&$-0.0352810$&$10.66$\\
$48$&$1$&$-0.0018170$&$-0.0019804$&$-0.0035956$&$10.89$\\
\addlinespace[2pt]
$64$&$-1$&$-0.1228287$&$-0.1192754$&$-0.1640519$&$11.60$\\
$64$&$0$&$-0.0197485$&$-0.0208146$&$-0.0320413$&$11.53$\\
$64$&$1$&$-0.0017580$&$-0.0018892$&$-0.0032655$&$11.49$\\
\bottomrule
\end{tabular}
\end{center}
The script \texttt{window.py} diagonalizes at $3n+45$ decimal digits. For the Airy kernel it squares the operator with kernel $\operatorname{Ai}(s+x+y)$ on the positive half-line, truncated to $[0,18]$, using Gauss--Legendre quadrature in double precision. Differentiating the square gives the negative rank-one kernel $-\operatorname{Ai}(s+x)\operatorname{Ai}(s+y)$ by integration at the lower endpoint. We use the resulting trace formula for the log derivative. The checks at orders 90 and 120 concern numerical stability and provide no certified error bound.

In these twelve tests the finite difference is more accurate. Both proven remainders have the same order. The accompanying \texttt{bulk.py} tests \eqref{bulk} separately at odd sizes through $101$ with $k=(n+1)/2$. At $n=101$ and $s=0$ the log error after subtracting the first correction, multiplied by $n^{2/3}$, is approximately $-0.0944$. The estimates here are local in $s$. Matching the correction to the fixed subcritical regime as $s$ tends to $-\infty$ remains open.

\paragraph{Disclosure.} OpenAI ChatGPT and Anthropic Claude assisted with mathematical exploration, proof development, numerical testing and review. ChatGPT assisted with the code and manuscript preparation. The proofs have not been formally verified.

\end{document}